\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\graphicspath{{../Figures/}}
\usepackage{pdflscape}
\usepackage{tikz}

\newcounter{changemark}
\newcommand{\MarginInsertionGlyph}{%
  \begin{tikzpicture}[x=.78ex,y=.78ex,baseline=-.45ex]
    \node[font=\scriptsize\sffamily,inner sep=0pt,outer sep=0pt,text=black!35]
      at (0,1.08) {a};
    \draw[draw=black!35,line width=.52pt,line cap=round,line join=round]
      (-.72,.28)--(0,-.50)--(.72,.28);
  \end{tikzpicture}%
}
\newcommand{\ChangeStart}{%
  \stepcounter{changemark}%
  \tikz[remember picture,overlay]\coordinate (changestart-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=12mm]current page.west |- changestart-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}
\newcommand{\ChangeEnd}{%
  \tikz[remember picture,overlay]\coordinate (changeend-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=-12mm]current page.east |- changeend-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}

\title{The Support of the Euclidean Decomposition of the\\
Multiplication Table}
\author{Fr\'ed\'eric D. W. Heidenthal-K\"onig\enspace\enspace\textit{in}\enspace\enspace D\kern0.141em I\kern0.141em A\kern0.141em L\kern0.141em O\kern0.141em G\kern0.141em U\kern0.141em E}
\date{19 March 2026}

\newtheorem{proposition}{Proposition}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}

\newcommand{\oeis}[1]{%
  \ifmmode
    \text{\normalfont\ttfamily #1}%
  \else
    {\normalfont\ttfamily #1}%
  \fi
}

\newcommand{\oeisentry}[1]{%
  \par\addvspace{0.8\baselineskip}%
  \noindent{\normalfont\ttfamily #1}\par
  \nopagebreak[4]\smallskip
}

\begin{document}

\maketitle
\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{D\'epos\'e le} 19 mars 2026. DOI de version : 10.5281/zenodo.19102498.\\
  \textit{Version canonique :} 13 septembre 2026. DOI de r\'ef\'erence : 10.5281/zenodo.22738403.\\
  31 octobre 2026. \textit{\'Etat : version canonique pr\'ecis\'ee.}
};
\end{tikzpicture}

\begin{tikzpicture}[remember picture,overlay]
  \node[anchor=center,inner sep=0pt] at
    ([xshift=4.5mm,yshift=-16.15mm]current page.north west) {\MarginInsertionGlyph};
\end{tikzpicture}

\begin{abstract}
For an integer \(n\ge1\), Euclidean division of the products \(ij\) with
\(1\le i,j\le n\) by \(n\) yields quotient--remainder pairs \((q,r)\), with
\[
ij=qn+r,
\qquad
0\le q\le n,
\qquad
0\le r<n.
\]
Their multiplicities define the array \(A(n,q,r)\) refining both the quotient
and remainder distributions of the \(n\times n\) multiplication table.

We study the support of this array. This support records exactly
which pairs \((q,r)\), or equivalently which integers \(k=qn+r\), occur as
products in the truncated multiplication table. We collect equivalent
formulations, elementary properties, and geometric structure, and emphasize
the resulting visual organization of the support. The support
isolates existence from multiplicity and identifies a natural geometric layer
of the classical multiplication table.
\end{abstract}

\section{Introduction}

The multiplication table of order \(n\) is one of the oldest arithmetic
objects. One may study either the multiplicity of products or the set of
distinct products appearing in the table.

Euclidean decomposition refines both by recording, for each
product \(ij\), its quotient and remainder upon division by \(n\). This yields
the array \(A(n,q,r)\), whose entries count how often each pair \((q,r)\)
occurs.

The present paper focuses on the support \(S\) of this array. Passing from
\(A(n,q,r)\) to its indicator removes multiplicity and isolates the existence
pattern. The resulting support is exactly the indicator of the set of products
appearing in the multiplication table, reorganized in Euclidean coordinates.

Our aim is elementary but structural. We formalize the support attached to the
Euclidean decomposition, record its equivalent formulations and elementary
consequences, and reveal its geometric organization in square-grid form.

\enlargethispage{\baselineskip}

\section{Definitions}

\begin{definition}
For \(n\ge1\), define
\[
A(n,q,r)
=
\#\{(i,j):1\le i,j\le n,\ ij=qn+r\},
\qquad
q\ge0,\quad 0\le r<n.
\]
\end{definition}

\noindent
Here the factors range over \(1,\ldots,n\), whereas the preceding
zero-based papers use \(0,\ldots,n-1\). Accordingly, the arrays in this
paper are the positive-indexed versions; in particular, the product \(n^2\)
contributes at
\[
(q,r)=(n,0).
\]

\begin{definition}
The support is
\[
S(n,q,r)
=
\begin{cases}
1, & \text{if }A(n,q,r)>0,\\
0, & \text{otherwise.}
\end{cases}
\]
\end{definition}

\noindent
Flattening via
\[
k=qn+r,
\]
define
\[
S(n,k)=1
\quad\Longleftrightarrow\quad
A\!\bigl(n,\lfloor k/n\rfloor,\ k\bmod n\bigr)>0,
\qquad
1\le k\le n^2.
\]
Equivalently,
\[
S(n,k)=1
\quad\Longleftrightarrow\quad
k=ab
\text{ for some }1\le a,b\le n.
\]
Thus the flattened support sequence records exactly which integers occur as
products in the \(n\times n\) multiplication table, while the Euclidean array
records the same information in quotient--remainder coordinates.

\noindent
For \(1\le k\le n^2\), one has
\[
0\le\left\lfloor\frac{k}{n}\right\rfloor\le n.
\]
The terminal quotient \(q=n\) occurs only at
\[
k=n^2,
\qquad
(q,r)=(n,0).
\]

\section{Elementary properties}

\begin{proposition}
For \(1\le k\le n^2\),
\[
S(n,k)=1
\quad\Longleftrightarrow\quad
k\text{ appears in the }n\times n\text{ multiplication table.}
\]
\end{proposition}

\begin{proof}
By definition,
\[
S(n,k)=1
\quad\Longleftrightarrow\quad
k=ab
\text{ for some }1\le a,b\le n,
\]
which is precisely the condition that \(k\) appear as an entry of the
\(n\times n\) multiplication table.
\end{proof}

\begin{proposition}[Divisor-pair criterion]
For \(1\le k\le n^2\),
\[
S(n,k)=1
\]
if and only if \(k\) has a divisor \(d\) satisfying
\[
1\le d\le n
\qquad\text{and}\qquad
\frac{k}{d}\le n.
\]
\end{proposition}

\begin{proof}
If \(S(n,k)=1\), then
\[
k=ab
\]
for some \(1\le a,b\le n\). Taking \(d=a\), one has
\[
d\mid k,
\qquad
1\le d\le n,
\qquad
\frac{k}{d}=b\le n.
\]

Conversely, if \(d\mid k\) satisfies
\[
1\le d\le n
\qquad\text{and}\qquad
\frac{k}{d}\le n,
\]
then
\[
k=d\cdot\frac{k}{d}
\]
is a product of two integers lying between \(1\) and \(n\). Hence
\[
S(n,k)=1.
\]
\end{proof}

\medskip
\noindent
\ChangeStart
The same divisor correspondence also gives the multiplicity exactly. If
\(k=qn+r>0\), then
\[
A(n,q,r)
=
\#\left\{d\mid k:
\left\lceil\frac{k}{n}\right\rceil\le d\le n
\right\}.
\]
Equivalently,
\[
A(n,q,r)
=
\begin{cases}
\#\{d\mid k:q\le d\le n\}, & r=0,\\[1mm]
\#\{d\mid k:q<d\le n\}, & 1\le r<n.
\end{cases}
\]
Indeed, choosing the first factor \(d\) determines the second as \(k/d\), and
\(k/d\le n\) is equivalent to
\(d\ge\lceil k/n\rceil\).\ChangeEnd

\medskip
\noindent
\ChangeStart
For \(1\le k\le n^2\), denote the admissible divisor window by
\[
W_n(k)
=
\left\{d\mid k:
\left\lceil\frac{k}{n}\right\rceil\le d\le n
\right\}.
\]
It is closed under complementary division:
\[
d\in W_n(k)
\quad\Longrightarrow\quad
\frac{k}{d}\in W_n(k).
\]
Indeed, \(d\ge k/n\) gives \(k/d\le n\), while \(d\le n\) gives
\(k/d\ge k/n\); integrality supplies the lower ceiling.  Hence
\(d\mapsto k/d\) is an involution of the window.  Its only possible fixed
point is \(d=\sqrt{k}\), which lies in the window exactly when \(k\) is a
square.  Thus the divisor window already contains the complementary pairing
behind the parity statement below.\ChangeEnd

\begin{proposition}[Boundary]
If
\[
qn+r>n^2,
\]
then
\[
S(n,q,r)=0.
\]
\end{proposition}

\begin{proof}
For all \(1\le i,j\le n\), one has
\[
ij\le n^2.
\]
Hence no equality
\[
ij=qn+r
\]
is possible when \(qn+r>n^2\).
\end{proof}

\begin{proposition}[Cardinality]
The number of integers represented in the support is
\[
\sum_{k=1}^{n^2}S(n,k)
=
\#\{ab:1\le a,b\le n\}.
\]
\end{proposition}

\begin{proof}
The sum on the left counts exactly those integers \(k\) for which
\[
S(n,k)=1.
\]
By definition, these are exactly the distinct integers that occur as products
\(ab\) with
\[
1\le a,b\le n.
\]
\end{proof}

\begin{proposition}[OEIS identities]
\leavevmode\par

\oeisentry{A394016}
Flattened support rows of the multiplication table.

\oeisentry{A027424}
Number of distinct products in the \(n\times n\) multiplication table. The row
sums satisfy
\[
\sum_{k=1}^{n^2}S(n,k)
=
\#\{ab:1\le a,b\le n\}
=
\oeis{A027424}(n).
\]

\oeisentry{A321165}
Sum of the distinct products in the \(n\times n\) multiplication table. The
weighted row sums satisfy
\[
\sum_{k=1}^{n^2}k\,S(n,k)
=
\oeis{A321165}(n).
\]

\end{proposition}

\begin{proof}
The first sum counts the distinct integers represented in the multiplication
table. The second sums those represented integers once each. The corresponding
sequences are recorded in OEIS entries \oeis{A027424} and \oeis{A321165}.
\end{proof}

\section{Representations of the support}

The support has three closely related representations.

\noindent
First, it may be viewed as the flattened binary row
\[
S(n,1),S(n,2),\dots,S(n,n^2).
\]

\noindent
Second, it may be arranged in Euclidean coordinates. Each represented integer
\(k\) is placed in the cell
\[
(q,r)
=
\bigl(\lfloor k/n\rfloor,\ k\bmod n\bigr),
\]
so that
\[
k=qn+r,
\qquad
0\le r<n.
\]

\noindent
Third, the flattened row may be divided into \(n\) consecutive blocks of
length \(n\) and arranged as an \(n\times n\) raster. Let \(u\) denote the
zero-based block index and \(v\) the zero-based position within that block:
\[
0\le u,v<n.
\]
The represented integer is then
\[
k=un+v+1.
\]
The relation between raster position and Euclidean coordinate is
\[
(q,r)
=
\begin{cases}
(u,v+1), & 0\le v<n-1,\\[1mm]
(u+1,0), & v=n-1.
\end{cases}
\]
Conversely,
\[
(u,v)
=
\begin{cases}
(q,r-1), & 1\le r<n,\\[1mm]
(q-1,n-1), & r=0.
\end{cases}
\]

\noindent
The coordinate correspondence is taken on the positive address set
\[
1\le qn+r\le n^2;
\]
Euclidean cells outside this set have zero support.

Thus the final column of the square raster is the remainder-zero seam. The
square raster and the quotient--remainder array contain the same support data,
but organize their cells according to different coordinate conventions.

\medskip
\noindent
\ChangeStart
Writing
\[
B_n(u,v):=S(n,un+v+1),
\qquad 0\le u,v<n,
\]
the universal frame begins with
\[
B_n(0,v)=1,
\qquad
B_n(u,n-1)=1.
\]
The first row represents \(1,\dots,n\), while the final column represents
\(n,2n,\dots,n^2\).

For every \(n\ge2\), the opposite edge is exact:
\[
B_n(n-1,v)=\mathbf 1_{\{v=n-1\}},
\]
and the preceding row is
\[
B_n(n-2,v)
=
\mathbf 1_{\{v=0\text{ or }v=n-1\}}.
\]
Indeed, a supported value above \(n(n-1)\) must use the factor \(n\), and the
only multiple of \(n\) there is \(n^2\).  In the preceding block, a product
without the factor \(n\) is at most
\[
(n-1)^2=n(n-2)+1,
\]
while the only supported multiple of \(n\) is \(n(n-1)\).  These identities
account exactly for the visible boundary skeleton of the raster.\ChangeEnd

\ChangeStart
\subsection*{Exact stride geometry of the raster}

\noindent
\textit{Divisor pillars.}
Let \(a\mid n\).  The \(n\) products
\[
a,2a,\ldots,na
\]
occupy exactly the raster positions
\[
0\le u<a,
\qquad
v+1\equiv0\pmod a.
\]
Indeed, the address of \((u,v)\) is \(k=un+v+1\).  Since \(a\mid n\), one has
\[
a\mid k
\quad\Longleftrightarrow\quad
a\mid(v+1),
\]
and the bound \(k\le an\) is equivalent to \(u<a\).  The locus contains
\(a(n/a)=n\) positions.  Thus every divisor stride of the frame becomes an
exact rectangular pillar family.

\medskip
\noindent
\textit{Affine rays.}
Fix \(1\le c<n\) and consider the supported products
\[
k=(n-c)b,
\qquad 1\le b\le n.
\]
Put
\[
h=\left\lfloor\frac{bc}{n}\right\rfloor.
\]
Their raster coordinates are
\[
u=b-h-1,
\qquad
v=n-1-(bc-hn),
\]
and therefore satisfy
\[
v+cu=(h+1)(n-c)-1.
\]
To see this, write \(bc=hn+t\), with \(0\le t<n\).  Then
\[
k-1=(b-h-1)n+(n-t-1),
\]
which gives the displayed coordinates by Euclidean division.  On every range
where \(h\) is fixed, the corresponding pixels therefore lie on an exact
integer line of slope \(-c\).

For \(c=1\) and \(1\le b<n\), one has \(h=0\), and the ray becomes the complete
anti-diagonal
\[
u+v=n-2,
\qquad 0\le u\le n-2.
\]
Together, the first row, the final column, and this anti-diagonal contain
\[
n+(n-1)+(n-2)=3n-3
\]
distinct supported cells.  Hence, for \(n\ge2\),
\[
\#\{ab:1\le a,b\le n\}\ge3n-3.
\]
\ChangeEnd

\section{First example: support triangle and its raster}

The family
\[
\bigl(S(n,k)\bigr)_{1\le k\le n^2},
\]
read by rows in \(n\), is OEIS sequence \oeis{A394016}
\cite{oeis-a394016}.\footnote{
The OEIS entry denotes the same support entry by the triangle notation \(T(n,k)\).
}

\noindent
Writing each row as a binary word without commas, the first six rows listed in
the sequence entry are
\[
\begin{aligned}
n=1:\;& 1,\\
n=2:\;& 1101,\\
n=3:\;& 111101001,\\
n=4:\;& 1111010110010001,\\
n=5:\;& 1111110111010011000100001,\\
n=6:\;& 111111011101001101010001100001000001.
\end{aligned}
\]

\noindent
Continuing the same definition gives
\[
\begin{aligned}
n=7:\;&
1111111111010111010110011001010000110000010000001,\\
n=8:\;&
1111111111010111010110011001010100110001010000011000000100000001.
\end{aligned}
\]

\noindent
Writing the eighth row in consecutive blocks of length \(8\) yields the square
raster
\[
\begin{array}{llllllll}
1&1&1&1&1&1&1&1\\
1&1&0&1&0&1&1&1\\
0&1&0&1&1&0&0&1\\
1&0&0&1&0&1&0&1\\
0&0&1&1&0&0&0&1\\
0&1&0&0&0&0&0&1\\
1&0&0&0&0&0&0&1\\
0&0&0&0&0&0&0&1
\end{array}
\]

\noindent
This illustrates the passage from the flattened support row to its square-grid
raster. A zero marks an integer \(k\) for which no divisor pair lies inside
the box
\[
1\le a,b\le n.
\]

\section{Geometric formulation}

The inequalities
\[
qn\le ij<(q+1)n
\]
organize the lattice points
\[
(i,j),
\qquad
1\le i,j\le n,
\]
into hyperbolic strips. At level zero the boundary consists of the coordinate
axes, which contain no positive input points.
For a fixed quotient \(q\), the support records which integer levels
\[
qn+r,
\qquad
0\le r<n,
\]
are reached by products inside the corresponding strip. Thus the Euclidean
support records not only whether a strip contains lattice points, but which
individual product values occur within it.

In the square raster, the same support is reorganized into consecutive blocks
of represented integers. The last column joins the multiples of \(n\) and
forms the remainder-zero seam between successive Euclidean blocks.

\clearpage
\section{Cloud chambers}

We now turn to visual representations of the support.
In the present paper, we focus on the square-grid display of the
positive-indexed support sequence. Starting from the flattened row
\[
S(n,k)=1
\quad\Longleftrightarrow\quad
k=ab
\text{ for some }1\le a,b\le n,
\qquad
1\le k\le n^2,
\]
we arrange the sequence
\[
\bigl(S(n,1),S(n,2),\dots,S(n,n^2)\bigr)
\]
into an \(n\times n\) black--white bitmap.

This square-grid display is the visual object emphasized in what follows. It
is obtained directly from the support sequence and may therefore be regarded
as a direct rendering of the multiplicative support. In large-\(n\)
instances, these images exhibit a striking internal organization, including
visible pillars, rays, frame effects, and structured regions of depletion.

\medskip
\noindent
We refer to these images as \emph{cloud chambers}.

\medskip
\noindent
The cloud chamber is not an auxiliary illustration of the support; it is the
support itself under the chosen square-grid rasterization. Each black pixel
records the presence of at least one factorization
\[
k=ab,
\qquad
1\le a,b\le n,
\]
at the corresponding position in the flattened support sequence.

\medskip
\noindent
Other closely related visualizations may also be defined. In particular, one
may represent the support directly in quotient--remainder coordinates by
considering Euclidean arrays of the form
\[
A(n,q,r)
=
\#\{(i,j):ij=qn+r\},
\]
with either zero-based or positive-indexed ranges for \((i,j)\).
These Euclidean chamber representations are mathematically natural, but they
will remain in the background of the present paper. Here we deliberately
concentrate on the square-grid display, since it provides the clearest and
most expressive visual form of the support sequence itself.

\clearpage

\begin{figure}[p]
\centering
\includegraphics[
  width=\textwidth,
  height=0.82\textheight,
  keepaspectratio
]{03_Figure_01_Support_n256.png}
\caption{
Square-grid display of the positive-indexed support sequence for \(n=256\).
The flattened support row is arranged into an \(n\times n\) bitmap. Black
pixels mark integers \(k\) that occur as products \(ab\) with
\(1\le a,b\le256\).
}
\label{fig:positive-square-grid-256}
\end{figure}

\clearpage
\newgeometry{top=1.5cm,bottom=2cm,left=1.5cm,right=1.5cm}

\begin{landscape}

\newlength{\pix}
\setlength{\pix}{0.1706mm}

\begin{figure}[p]
\centering

\begin{minipage}[b]{0.49\linewidth}
\centering
\includegraphics[
  width=\dimexpr768\pix\relax
]{03_Figure_02a_Support_n768.png}

\medskip
{\small \(n=768\)}
\end{minipage}
\hfill
\begin{minipage}[b]{0.49\linewidth}
\centering
\includegraphics[
  width=\dimexpr769\pix\relax
]{03_Figure_02b_Support_n769.png}

\medskip
{\small \(n=769\)}
\end{minipage}

\caption{
Square-grid displays of the positive-indexed support sequence for \(n=768\)
and \(n=769\). In each case, the flattened support row is arranged into an
\(n\times n\) bitmap. Black pixels mark integers \(k\) that occur as products
\(ab\) with \(1\le a,b\le n\).
}
\label{fig:positive-square-grid-768-769}
\end{figure}

\end{landscape}

\restoregeometry
\clearpage

\newgeometry{top=1.3cm,bottom=1.8cm,left=1.4cm,right=1.4cm}

\begin{figure}[p]
\centering

\begin{minipage}[t][0.84\textheight][t]{\textwidth}
\centering
\vspace*{0pt}
\includegraphics[
  width=\textwidth,
  height=0.84\textheight,
  keepaspectratio
]{03_Figure_03_Support_n2048.png}
\end{minipage}

\vspace{-4.8em}
\caption{
Square-grid display of the positive-indexed support sequence for \(n=2048\).
The flattened support row is arranged into an \(n\times n\) bitmap. Black
pixels mark integers \(k\) that occur as products \(ab\) with
\(1\le a,b\le2048\).
}
\label{fig:positive-square-grid-2048}

\vspace{0.8em}
\begin{center}
\phantom{„Das Wesen der Mathematik liegt gerade in ihrer Freiheit.“}\\
\phantom{Georg Cantor}
\end{center}
\end{figure}

\clearpage
\restoregeometry

\section{Parity and the diagonal subset}

For \(1\le k\le n^2\), define the multiplicity
\[
M(n,k)
:=
\#\{(i,j):1\le i,j\le n,\ ij=k\}.
\]
Equivalently,
\[
M(n,k)
=
A\!\bigl(n,\lfloor k/n\rfloor,\ k\bmod n\bigr).
\]

\begin{proposition}
For \(1\le k\le n^2\),
\[
M(n,k)\equiv1\pmod2
\quad\Longleftrightarrow\quad
k=a^2
\text{ for some }1\le a\le n.
\]
\end{proposition}

\begin{proof}
The involution
\[
(i,j)\longmapsto(j,i)
\]
pairs every off-diagonal factorization of \(k\) with a distinct transposed
factorization. Hence all off-diagonal contributions have even total
multiplicity.

The fixed points of the involution are exactly the diagonal pairs
\[
(i,i),
\]
which occur precisely when
\[
k=i^2.
\]
Therefore the multiplicity of \(k\) is odd exactly when \(k\) is a square
represented on the diagonal of the multiplication table.
\end{proof}

\noindent
Thus the parity subset of the support consists exactly of the positions
representing
\[
1^2,2^2,\dots,n^2.
\]
\ChangeStart
These are \(n\) distinct positions. Hence
\[
\#\{k:1\le k\le n^2,\ M(n,k)\equiv1\pmod2\}=n.
\]\ChangeEnd

\clearpage
\newgeometry{top=1.3cm,bottom=1.8cm,left=1.4cm,right=1.4cm}

\begin{figure}[p]
\centering

\begin{minipage}[t][0.84\textheight][t]{\textwidth}
\centering
\vspace*{0pt}
\includegraphics[
  width=\textwidth,
  height=0.84\textheight,
  keepaspectratio
]{03_Figure_04_Support_Parity_Overlay_n2048.png}
\end{minipage}

\vspace{-4.8em}
\caption{
Square-grid display of the positive-indexed support sequence for \(n=2048\),
with the exact parity subset overlaid. The marked cells are precisely the square
positions \(k=a^2\), \(1\le a\le n\), for which
\(A\!\bigl(n,\lfloor k/n\rfloor,\ k\bmod n\bigr)\equiv1\pmod 2\).
The central pixel of each mark is the exact parity cell; the surrounding faint
halo is included only for visibility and carries no additional support or parity
information.
}
\label{fig:positive-square-grid-parity-2048}

\vspace{0.8em}
\begin{center}
\emph{„Das Wesen der Mathematik liegt gerade in ihrer Freiheit.“}\\
\smallskip
Georg Cantor
\end{center}
\end{figure}

\clearpage
\restoregeometry

\clearpage
\newgeometry{top=1.3cm,bottom=1.8cm,left=1.4cm,right=1.4cm}

\begin{figure}[p]
\centering

\begin{minipage}[t][0.84\textheight][t]{\textwidth}
\centering
\vspace*{0pt}
\includegraphics[
  width=\textwidth,
  height=0.84\textheight,
  keepaspectratio
]{03_Figure_05_Parity_Only_n2048.png}
\end{minipage}

\vspace{-4.8em}
\caption{
Square-grid display of the exact parity subset of the positive-indexed support
sequence for \(n=2048\). The marked cells are precisely the square positions
\(k=a^2\), \(1\le a\le n\), for which
\(A\!\bigl(n,\lfloor k/n\rfloor,\ k\bmod n\bigr)\equiv1\pmod 2\).
The central pixel of each mark is the exact parity cell; the surrounding faint
halo is included only for visibility and carries no additional parity
information.
}
\label{fig:positive-square-grid-parity-only-2048}

\vspace{0.8em}
\begin{center}
\phantom{\emph{„Das Wesen der Mathematik liegt gerade in ihrer Freiheit.“}}\\
\smallskip
\phantom{Georg Cantor}
\end{center}
\end{figure}

\clearpage
\restoregeometry

\section{Program and reproducibility}

The visualizations in this paper are generated directly from the defining
support sequence
\[
S(n,k)=1
\quad\Longleftrightarrow\quad
k=ab
\text{ for some }1\le a,b\le n,
\qquad
1\le k\le n^2.
\]
For each fixed \(n\), the flattened support row
\[
\bigl(S(n,1),S(n,2),\dots,S(n,n^2)\bigr)
\]
is arranged into an \(n\times n\) bitmap. In this way, the binary support
raster is obtained directly from the support sequence, with no smoothing,
interpolation, or approximation. In Figures 4 and 5, enlarged marks are used
to indicate square positions for visibility.

\medskip
\noindent
A minimal implementation is as follows:

\begin{verbatim}
import numpy as np

n = 256
row = np.zeros(n * n, dtype=np.uint8)

for a in range(1, n + 1):
    row[a - 1:a * n:a] = 1

grid = row.reshape(n, n)
\end{verbatim}

\medskip
\noindent
For each \(a\), the slice
\[
a-1,\ 2a-1,\ \dots,\ na-1
\]
marks the zero-based positions corresponding to
\[
a,2a,\dots,na.
\]
In the flattened array, this is a strided traversal: the step \(a\) acts as
the memory stride that visits exactly the positions belonging to the
multiples of \(a\). Thus the arithmetic progression and the computational
memory stride coincide directly.
Taking the union over
\[
1\le a\le n
\]
therefore marks exactly the products \(ab\) with
\[
1\le a,b\le n.
\]
The resulting row is then reshaped into the \(n\times n\) raster orientation
used throughout the figures.

\end{document}